%% file: paper.tex
\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\input{preamble}
\newcommand{\shorttitle}{Both signs of the Mertens function}
\hypersetup{pdftitle={Both signs of the Mertens function on logarithmic windows},pdfauthor={Robert Barritz}}
\begin{document}
\paperheading{Both signs of the Mertens function on logarithmic windows}
\noindent\textbf{Abstract.}
Write $M(x)=\sum_{n\le x}\mu(n)$. We prove that every interval $[Y,Y\log Y]$ with $Y\log Y\ge94$ and $Y>1$ contains values $M(x)>\sqrt{x}/300$ and $M(x)<-\sqrt{x}/300$. The starting value of $Y$ is exact. A positive average obtained by dividing Riemann's theta transform by one conjugate quadratic satisfies a forced harmonic oscillator equation. Its two extrema give both signs without information on the reciprocal derivatives of zeta at its zeros. A separate argument gives the same signed bounds in $[Y,AY\sqrt{\log Y/\log\log Y}]$ for some $A$ and sufficiently large $Y$. The first result uses one certified zero. The second uses a recent bound for the Mertens function.

\smallskip\noindent\textbf{Assurance status.}
Both results are provisional. AI reviewers examined the seven-page draft and its eight-page revision. Separate sieves confirmed the finite witnesses, and interval quadrature checked the numerical bounds in the first theorem. The reviewers checked the use of the recent estimate in the second theorem. Its full proof has not been audited here. No human mathematical examination is recorded.

\section{Two signs in one interval}
Pintz proved that a zeta zero forces large absolute values of $M$ on every sufficiently late interval $[Z/(100\log Z),Z]$. A large absolute mean on such an interval allows either sign. He also proved that both signs occur at square-root size on a wider interval \cite{p1,p2,p3,chapter}. We use a positive weighted average of $M$ whose sign can be prescribed by adjusting its center within one period.

\begin{theorem}\label{explicit}
Let $Y_*>1$ be the solution of $Y_*\log Y_*=94$. For every real $Y\ge Y_*$ there are $x_+,x_-\in[Y,Y\log Y]$ with
\[
                     M(x_+)>\sqrt{x_+}/300,\qquad
                     M(x_-)<-\sqrt{x_-}/300 .
\]
The onset $28.1610753<Y_*<28.1610754$ is best possible for this assertion. The least integer $Y_0$ for which the conclusion holds for every real $Y\ge Y_0$ is $29$.
\end{theorem}

\begin{theorem}\label{shorter}
There are $A>0$ and $Y_0$ such that the same two inequalities hold in every
\[
                [Y,\;AY\sqrt{\log Y/\log\log Y}],\qquad Y\ge Y_0.
\]
\end{theorem}
For the first theorem we choose a zero of the completed zeta function on the critical line. Dividing out its quadratic factor gives a nonnegative kernel. Averaging $M$ against that kernel cancels the zeta factor and leaves an oscillator with known amplitude. One period supplies its two extrema. The kernel tails control how much of each extremum survives truncation; a finite table covers the remaining small windows. For the second theorem a stronger bound for $M$ reduces the necessary truncation radius. Its proof supplies no numerical $A$ or $Y_0$.

\para{Comparison with Pintz}
Write $\log_2 Z=\log\log Z$. Part~I bounds $Z^{-1}\int_{Z/(100\log Z)}^Z |M(x)|\,dx$ from below, as restated in Part~II, (1.8). Part~II gives a sign change on $[Z\exp(-3(\log_2 Z)^{3/2}),Z]$. Part~III, Corollary~1, gives both strict signs with coefficient $1/136000$ on $[Z\exp(-5(\log_2 Z)^{3/2}),Z]$ for sufficiently large $Z$. Its general theorem tracks an individual zero $\rho$ at the scale $x^{\Re\rho}$ and gives the coefficient $1/(48|\rho|^3)$. Kaczorowski and Pintz also gave general signed results on power intervals \cite{kp}. Pintz's Budapest account already uses multiplication by zeta in an auxiliary transform, and Part~III uses a Gaussian and powers of a sinc factor for localization. The additional feature used here is positivity after dividing the \emph{completed} zeta transform by a chosen zero pair. This supplies an exact oscillator for the signed function. The scale of the interval is then read from the tails of its kernel.

\input{filter}
\input{constants}
\input{prefix}
\input{shorter}
\input{assurance}

\input{bibliography}
\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.03in,top=.87in,bottom=.91in]{geometry}
\usepackage{microtype,enumitem,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=teal!60!black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\setlist[enumerate]{leftmargin=1.7em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{locallemma}{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\e}{\mathrm e}

\newcommand{\R}{\mathbb R}

\newcommand{\paperheading}[1]{\thispagestyle{plain}\begin{center}{\Large\bfseries #1\par}\vspace{6pt}Robert Barritz\par Prepared with substantive AI assistance\par{\small Preprint $\cdot$ Version 1 $\cdot$ 24 November 2026}\end{center}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

%% file: filter.tex
\section{A positive kernel and its oscillator}
Let $\xi(s)=s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)/2$. Jacobi's theta transformation gives
\begin{equation}\label{xitheta}
 \xi(s)=\int_{\R}\Phi(v)\e^{(s-1/2)v}\,dv,\qquad
 \Phi(v)=\e^{v/2}\sum_{k\ge1}(4r_k^2-6r_k)\e^{-r_k},\qquad r_k=\pi k^2\e^{2v}.
\end{equation}
The series formula holds for every real $v$. For the normalization, integrate each summand for $\Re s>1$ with the substitution $r=r_k$. Its Mellin factor is $[2\Gamma(s/2+2)-3\Gamma(s/2+1)]\pi^{-s/2}k^{-s}$, as required. The theta transformation gives $\Phi(-v)=\Phi(v)$, hence double-exponential decay at both ends and entire continuation of the integral. Positivity is termwise for $v\ge0$ and extends by symmetry. Wintner proved that $\Phi$ decreases for $v>0$ \cite[Thm.~2.1(v), with references]{csordas}. We include bounds in the next section.

Fix a critical-line zero $\rho=1/2+i\gamma$ with $14.134725<\gamma<14.134726$. Opposite signs of the real $\xi(1/2+it)$ at the endpoints certify existence, as detailed below. Simplicity plays no role. Define
\begin{equation}\label{hdef}
 h(v)=\frac{1}{\gamma}\int_v^\infty\Phi(w)\sin(\gamma(w-v))\,dw
     =\frac{1}{\gamma}\int_{-\infty}^v\Phi(w)\sin(\gamma(v-w))\,dw .
\end{equation}
The identity follows from the vanishing Fourier integral in \eqref{xitheta}, after multiplying by $\e^{-i\gamma v}$ and taking imaginary parts. Set $b=\pi/\gamma$. For $v\ge0$, pairing successive half-periods of the right integral gives
\[
 \gamma h(v)=\sum_{j\ge0}\int_0^b
 [\Phi(v+2jb+u)-\Phi(v+(2j+1)b+u)]\sin(\gamma u)\,du\ge0 .
\]
Each bracket is nonnegative because $\Phi$ decreases on $[0,\infty)$. Substituting $w\mapsto-w$ in the left integral gives $h(-v)=h(v)$, which proves positivity on the other half-line as well. Both $h$ and $h'$ inherit double-exponential tails. Differentiation and integration by parts give
\[
 h''+\gamma^2h=\Phi,\quad
 (z^2+\gamma^2)\int_\R h(v)\e^{zv}dv=\xi(1/2+z),\quad
 H_0:=\int_\R h=\xi(1/2)/\gamma^2>0.
\]

Extend $F(t)=\e^{-t/2}M(\e^t)$ by zero for $t<0$, and let $I(t)=\int_\R F(t+v)h(v)dv$. Put $J(w)=(w-1)\pi^{-w/2}\Gamma(w/2)/2$. The cancellation behind the proof is visible in the bilateral Laplace transform. For $\Re s>1/2$ write $w=s+1/2$. Since $|M(x)|\le x$ for $x\ge1$ and $h$ has double-exponential tails, absolute convergence permits the change of order:
\[
 \int_{\R}\e^{-st}I(t)\,dt
 =\underbrace{\frac{1}{w\zeta(w)}}_{\int \exp(-st)F(t)\,dt}\,
   \underbrace{\frac{\xi(w)}{s^2+\gamma^2}}_{\int \exp(sv)h(v)\,dv}
 =\frac{J(w)}{s^2+\gamma^2}.
\]
The first factor follows by integrating each jump of $M$. The zeta factors cancel identically. The poles at $\pm i\gamma$ in the resulting continuation produce one sinusoid. The following real-variable calculation gives an explicit bound for everything left over.

\begin{lemma}\label{osc}
Put $z=\pi\e^{-2t}$, $j(t)=(2z-1)\e^{-z}$. Then
\[
 I''(t)+\gamma^2 I(t)=\e^{-t/2}j(t).
\]
For $t\ge0$ the function $I(t)$ differs from $\Im(\e^{i\gamma t}J(\rho))/\gamma$ by at most $\e^{-t/2}/196+\e^{-5t/2}$.
\end{lemma}
\begin{proof}
Transfer differentiation to $h$ by writing $I(t)=\int F(w)h(w-t)\,dw$. The tails of $h,h'$ and $h''$ and the bound $|F(w)|\le\e^{w/2}$ justify both derivatives. Expand $M$ before integrating against $\Phi$. On $v\ge\log n-t$ the integral of the $k$th summand of $\e^{-v/2}\Phi(v)$ equals $(2z(nk)^2-1)\exp(-z(nk)^2)$ by the same change of variables. Its absolute integral is at most $(2z(nk)^2+5)\exp(-z(nk)^2)$. The double sum of these bounds is finite at each fixed $t$. Grouping by $m=nk$ leaves the factor $\sum_{n\mid m}\mu(n)=\mathbf1_{m=1}$. The single surviving term is $j(t)$, proving the equation.

Both $I$ and $I'$ vanish in the limit at $-\infty$ by the right tails in \eqref{hdef} and the support of $F$. The solution is
\[
 I(t)=\gamma^{-1}\int_{-\infty}^t \e^{-w/2}j(w)\sin(\gamma(t-w))\,dw .
\]
Extending to the whole line produces the stated sinusoid because $j=(d/dw-1)\exp(-\pi\e^{-2w})$ and $\int_\R \e^{-sw}j(w)\,dw=J(s)$ for $\Re s>0$. For the omitted part $w>t$, write $j=-1+(1+j)$ with $0\le1+j(w)\le3\pi\e^{-2w}$. The constant contributes $-\e^{-t/2}/(\gamma^2+1/4)$ to $I$ minus the sinusoid. For the stated bound we take the modulus of the complex tail integral before taking its imaginary part, giving $\e^{-t/2}/|1/2+i\gamma|$ before division by $\gamma$. The full error is at most
\[
 \frac{\e^{-t/2}}{\gamma|1/2+i\gamma|}
 +\frac{3\pi\,\e^{-5t/2}}{(5/2)\gamma}\le \frac{\e^{-t/2}}{196}+\e^{-5t/2}.
 \qedhere
\]
\end{proof}

%% file: constants.tex
\section{The analytic range $Y\ge \exp(20)$}
This section keeps the selected extrema inside one interval and bounds the amplitude lost by truncating the positive average.

\para{Bounds for the kernel}
For $v\ge1/10$ all $r_k>3.7$. Each summand in \eqref{xitheta} has logarithmic derivative $5/2+2r_k/(r_k-3/2)-2r_k<0$. On $0\le v\le1/10$ its second derivative equals $\exp(v/2-r_k)Q(r_k)$, where
\[
 Q(r)=16r^4-112r^3+165r^2-75r/2.
\]
For $3\le r\le4$, the convex quadratic $16r^2-112r+165$ is at most $-27$, so $Q(r_1)\e^{-r_1}\le-243\e^{-4}<-4$. The total positive contributions from $k\ge2$, after removing $\e^{v/2}$, are bounded by
$\sum_{k\ge2}(16(3k^2)^4+165(3k^2)^2)\e^{-3k^2}<3$.
Indeed $r^j\e^{-r}$ decreases for $r\ge j$, its first majorizing term is less than $12/5$, and successive terms have ratio at most $(3/2)^8\e^{-15}<1/100$. Thus $\Phi''<0$ near zero, which together with $\Phi'(0)=0$ supplies a direct proof of the required monotonicity.

For $v\ge5/4$, successive terms in $\sum r_k^2\e^{-r_k}$ have ratio at most $16\exp(-3r_1)<1/2$. Hence $\Phi(v)\le8\e^{v/2}r_1^2\e^{-r_1}\le\exp(-2\e^{2v})$. The last inequality follows from $(\pi-2)\e^{2v}\ge\log(8\pi^2)+(9/2)v$, first at $5/4$ and then by differentiation. Equation \eqref{hdef}, symmetry and $\e^{2w}\ge1+2w$ now give
\begin{equation}\label{htail}
 0\le h(v)\le\frac{\exp(-2\e^{2|v|})}{4\gamma\e^{2|v|}}\quad(|v|\ge5/4).
\end{equation}

\para{Truncating without losing either sign}
Let $U=\log Y\ge20$, $r=\tfrac12\log(5U/8)>5/4$, $L_\gamma=2\pi/\gamma$. As $t$ traverses $[U+r,U+r+L_\gamma]$, the sinusoid of Lemma~\ref{osc} attains both extrema. Keeping only $|v|\le r$ uses points with $U\le t+v\le U+2r+L_\gamma<U+\log U$, since $\exp(2\pi/14)<8/5$. Furthermore,
\[
 \int_{|v|>r}\e^{v/2}h(v)\,dv
 \le\frac{2\e^{r/2}\exp(-2\e^{2r})}
 {(4\gamma\e^{2r})(4\e^{2r}-1/2)} .
\]
For the positive tail use $\e^{2(r+w)}\ge\e^{2r}(1+2w)$ for $w\ge0$; reflection bounds the other tail by the same expression. The denominator exceeds $30000$. Multiplication by $\e^{t/2}$ bounds the discarded integral of $F$, using $|F(t+v)|\le\e^{(t+v)/2}$. Its magnitude is at most $2\exp(-3U/4+r+1/2)/30000<\e^{-12}/10000$. The bound holds at $U=20$ since $r(20)<3/2$ and decreases thereafter. Lemma~\ref{osc} bounds the oscillator remainder by $\e^{-85/8}/196+\e^{-50}$. Write $D$ for the sum of these last three error bounds.

\para{Size of the margin}
The normalized amplitude at an extremum is
\[
 A_0=\frac{|J(\rho)|}{\gamma H_0}
     =\frac{4\gamma|\rho-1|(\sqrt2-1)}{\eta(1/2)}
        \frac{|\Gamma(1/4+i\gamma/2)|}{\Gamma(1/4)},
 \qquad \eta(s)=(1-2^{1-s})\zeta(s).
\]
For reference, the enclosures below use the entire bracket for $\gamma$ in the amplitude calculation. Intervals in the first two rows also follow by the real integral \eqref{xitheta}.
\[
\begin{array}{ll}
\toprule
\text{Quantity}&\text{Outward enclosure}\\\midrule
\xi(1/2+14.134725\,i)&[1.9597,1.9599]\cdot10^{-10}\\
\xi(1/2+14.134726\,i)&[-1.1868,-1.1866]\cdot10^{-9}\\
H_0&[0.00248820,0.00248822]\\
A_0&[0.00350459,0.00350463]\\
D/H_0&[0.00005007,0.00005009]\\\bottomrule
\end{array}
\]
The endpoint signs prove the zero exists by continuity and real-valuedness on the critical line. For the independent integral enclosure, keep six theta modes on $[0,2]$ in $2\int\Phi(v)\cos(\gamma v)\,dv$. For $k\ge7$ the omitted integral on this segment is bounded by $96(49\pi)^2\e^{-49\pi}$, using the decreasing $r^2\e^{-r}$ and summing geometrically. The rest beyond $2$ is bounded by $2\exp(-2\e^4)/(4\e^4)$. Their sum is less than $10^{-45}$. The support gives the 160-bit ball quadrature with these tails and a separate special-function enclosure.

The lower amplitude endpoint minus the upper normalized error is $0.00345450>1/300$. For $a>0$, the Euler limit for $\Gamma$ and its complex conjugate give
\[
 \frac{|\Gamma(a+it)|^2}{\Gamma(a)^2}
 =\prod_{n=0}^{\infty}\left(1+\frac{t^2}{(n+a)^2}\right)^{-1}.
\]
Each factor decreases with $|t|$. For a rational check take $a=1/4$ and $y=707/100>\gamma/2$. Then
\[
 \left(1-\frac{y^2}{2\cdot399}\right)^2
  \prod_{n=0}^{399}\left(1+\frac{y^2}{(n+a)^2}\right)^{-1}
   > (1/160000)^2 .
\]
The gamma modulus product and $\sum_{n\ge400}(n+a)^{-2}<1/399$ make $1/160000$ a lower bound for the gamma ratio. The first twelve terms of Euler's transform of the alternating series give $3/5<\eta(1/2)<303/500$. Indeed its $k$th forward difference is $\pi^{-1/2}\int_0^\infty t^{-1/2}\e^{-t}(1-\e^{-t})^k\,dt\in[0,1]$, and the omitted transformed weights total $2^{-12}$. Adjacent multiples of $10^{-9}$ enclosing $1/\sqrt{j+1}$ suffice for these twelve terms. Also $\Gamma(1/4)>69/20$ by the cubic Taylor lower bound on $[0,1]$ and $\frac12\int_1^2\e^{-t}dt>1/10$. Substituting into $H_0=\pi^{-1/4}\Gamma(1/4)\eta(1/2)/(8(\sqrt2-1)\gamma^2)$ gives $H_0>1/440$. The remaining strict inequality is
\[
 \frac{4(1413/100)^2(414/1000)}{(303/500)\,160000}
      -440\bigl(\e^{-85/8}/196+\e^{-50}+\e^{-12}/10000\bigr)>\frac1{300}.
\]
The exact finite products and Taylor tail estimates used in these comparisons are supplied in \texttt{checks/check\_constants.py}. At the positive (respectively negative) extremum, the truncated integral therefore exceeds $H_0/300$ (respectively is less than $-H_0/300$). Its measure is nonnegative and has mass at most $H_0$, so a point of each required sign and strict size occurs in the common window. This proves Theorem~\ref{explicit} for $Y\ge\e^{20}$.

%% file: prefix.tex
\section{The exact onset}
Each column lists an integer witness $n$ and its Mertens value. Nine points of each sign suffice to bridge the analytic and elementary ranges.
\begin{center}
\begin{tabular}{rr@{\hspace{2em}}rr}
\toprule
$n_+$&$M(n_+)$&$n_-$&$M(n_-)$\\\midrule
100&1&92&$-1$\\
418&1&412&$-1$\\
2\,337&1&2\,466&$-9$\\
13\,702&4&17\,747&$-4$\\
128\,841&64&153\,077&$-96$\\
1\,111\,041&70&1\,438\,832&$-68$\\
14\,741\,002&666&19\,090\,027&$-396$\\
232\,367\,340&2\,961&300\,922\,446&$-2\,318$\\
1\,686\,493\,024&991&1\,547\,241\,306&$-11\,994$\\\bottomrule
\end{tabular}
\end{center}
Start each column at $p=30$. Each next $n$ satisfies $p<n\le p\log p$ and $90000M(n)^2>n$. Since $Y\log Y$ is increasing for $Y\ge p\ge30$, every real $p\le Y\le n$ satisfies $Y\le n\le p\log p\le Y\log Y$. This places $n$ in $[Y,Y\log Y]$. Each column ends above $5\cdot10^8>\e^{20}$. For a rational check of the links take the integer $k$ such that $2^k\le p<2^{k+1}$ and put $a=2^k$. Then $\log p\ge69k/100+2(p-a)/(p+a)$, using $\log 2>69/100$ and $\log t\ge2(t-1)/(t+1)$ for $t\ge1$.

Three calculations give the displayed values. The first sieves $\mu$ through $1\,200\,000$, then uses $M(n)=1-\sum_{j=2}^n M(\lfloor n/j\rfloor)$, grouping equal quotients. The second sieves only to $m=\lfloor\sqrt n\rfloor$ using smallest prime factors. Since $\mu=\mu*\mu*\mathbf1$, the two conditions $a\le m$ or $b\le m$ cover all products $abc\le n$. Summing the two pieces and subtracting their intersection gives
\[
 M(n)=2M(m)-\sum_{a,b\le m}\mu(a)\mu(b)\lfloor n/(ab)\rfloor .
\]
The third calculation sums odd, squarefree signs directly in segments. If $S_o(n)=\sum_{k\le n,\ k\ {\rm odd}}\mu(k)$, then $M(n)=S_o(n)-S_o(\lfloor n/2\rfloor)$. This route evaluates the full range through the largest witness; it uses neither of the large-argument recurrences.

Direct summation gives $M(n)\le0$ for $2\le n<94$, $M(92)=-1$ and $M(94)=1$. Thus $92$ and $94$ serve every $Y\in[Y_*,30]$, including $Y=Y_*$. For $1<Y<\e$ the right endpoint is below $Y$. For $\e\le Y<Y_*$ the upper endpoint falls below $94$ and no positive witness exists. These inequalities establish optimality of the stated onset for the fixed window and amplitude. Rational Taylor bounds comparing $Y$ with $\exp(94/Y)$ certify its decimal bracket.

%% file: shorter.tex
\section{A shorter window without numerical constants}\label{sec:short}
The verified result on RH \cite{rh} supplies the hypothesis of the following estimate. Thus its application already proves Theorem~\ref{shorter}. The estimate itself is a separate analytic input from an unrefereed preprint. We also give the original case argument, which avoids importing the global RH theorem. Neither route affects the explicit onset of Theorem~\ref{explicit}.

\subsection*{Truncation with the Mertens upper bound}
Bui, Florea and Heycock \cite[Thm.~1.4, $k=1$]{bfh} obtain under RH, for some fixed $C$ and large $w$,
\[
 |F(w)|\ll\exp(C\sqrt{w/\log w}).
\]
Put $Q(U)=\sqrt{U/\log U}$ and $r=\frac12\log Q(U)+b$. For $t\in[U+r,U+r+2\pi/\gamma]$ and $r<|v|\le U/2$, the absolute value of $F(t+v)$ is $O(\exp(C'Q(U)))$. Bound the mass of these tails of $h$ by $O(\exp(-c_0\e^{2r}))$ using \eqref{htail}. Choose a fixed $b$ large enough that the product tends to zero. For $|v|>U/2$, the elementary bound $|F(t+v)|\le\e^{(t+v)/2}$ on its support and the same double-exponential tail give $o(1)$. Lemma~\ref{osc} has an error tending to zero while the normalized amplitude exceeds $1/300$. The support interval has right endpoint $Y\exp(2r+2\pi/\gamma)=AYQ(U)$.

\subsection*{An alternative argument by cases}
The following implication records the localization obtained from an off-line zero. Its hypothesis is counterfactual for Riemann's zeta function by \cite{rh}. We retain it to exhibit a proof by cases independent of that citation.

\begin{proposition}\label{off}
Suppose $\rho_*=\beta+i\tau$ is a zeta zero with $\beta>1/2$ and $\tau>0$. There are $c>0$, $C_*>1$ and $Y_1$, depending on the zero, such that every $[Y,C_*Y]$, $Y\ge Y_1$, contains $x_+,x_-$ with $M(x_+)>c x_+^\beta$ and $M(x_-)<-c x_-^\beta$.
\end{proposition}
Let $m_*$ be the multiplicity of $\rho_*$ and choose $1/2<\sigma_0<\sigma_1<\beta$. For $\Re s>1$ write $\mathcal M(s)=1/(s\zeta(s))$, the Laplace transform of $M(\e^t)$ extended by zero to $t<0$. Two lemmas give the measure and the estimate needed for inversion.

\begin{locallemma}[Compact positive filter]
There is a compactly supported probability $\nu$ on $[0,\infty)$ whose multiplier
$W(s)=\int \exp((s-\beta)v)\,d\nu(v)$ cancels all poles of $\mathcal M$ in $\Re s>\sigma_0$ except for a simple conjugate pair in $\mathcal M W$ at $\rho_*,\bar\rho_*$. It factors as $W_1 W_2$, where $W_1$ provides these cancellations and $W_2$ is $O(\exp(-c'\sqrt{|\Im s|}))$ uniformly on $\sigma_1\le\Re s\le2$ for some $c'>0$.
\end{locallemma}
\begin{proof}
There are no real zeta zeros in $(0,1)$, since the alternating eta series is positive there and $1-2^{1-s}<0$ for real $s$ in that interval. Let $\rho'=\beta'+i\tau'$ range over distinct positive-ordinate zeros in that half-plane. Write $N(\sigma,T)$ for the number of zeros with $\Re\rho\ge\sigma$ and $0<\Im\rho\le T$, counted with multiplicity. Ingham's bound is $N(\sigma,T)\ll T^{3(1-\sigma)/(2-\sigma)}(\log T)^5$. The exponent is less than one for $\sigma>1/2$, giving $N(\sigma_0,T)\ll_{\sigma_0}T^{1-\delta}$ for some $\delta>0$ \cite{density}. By partial summation,
\[
 \sum_{\rho'} m_{\rho'}/\tau'<\infty .
\]
For each pair other than the target take a probability on $\{0,\ell\}$ with $\ell=\pi/\tau'$ and mass $\exp((\beta'-\beta)\ell)/(1+\exp((\beta'-\beta)\ell))$ at $0$. Its multiplier $\int \exp((s-\beta)v)d\nu(v)$ has simple zeros at the pair. A factor can vanish at the target only if $\beta'=\beta$ and $\tau/\tau'$ is an odd integer $q$. In this case $q>1$ and the uniform measure at $2\pi j/(q\tau')$, $0\le j<q$, kills $\rho'$ and has value $1$ at $\rho_*$. If $\tau/\tau'$ is odd but $\beta'\ne\beta$, the mass $a$ at zero differs from $1/2$ and the modulus at the target is $|2a-1|>0$. Use one factor per multiplicity. For high $\tau'$, the surviving modulus at $\rho_*$ is at least $\cos(\tau\ell/2)\ge1-O_\tau(\ell^2)$ by projecting the two unit phases onto their midpoint. The product of surviving moduli is therefore positive, including the finitely many nonresonant low factors. Finally include $m_*-1$ copies of the equal-weight two-point measure at $0,\pi/\tau$ to leave a simple pole at $\rho_*$. This form of positive averaging is related to \cite{barritz}.

\para{Convergence and smoothing}
The support lengths are summable. The infinite convolution exists as the distribution of a sum of independent variables bounded by these lengths. Its multiplier converges uniformly on compact sets, since a factor of support length $b$ differs from $1$ by at most $|s-\beta|b\exp(|s-\beta|b)$. At a zero of multiplicity $m$ omit its $m$ designated factors first. The remaining product is holomorphic by the same estimate, so restoring those factors gives a zero of order at least $m$. Convolve also the uniform probabilities on $[0,d/j^2]$, $j\ge1$, with $d>0$ small. The extra multiplier is nonzero at $\rho_*$ by its sinc product. For example, take $0<d<2\pi/\tau$. None of the uniform factors then vanishes at the target, and the sum of their squared lengths is finite. The modulus of the smoothing multiplier on $\sigma_1\le\Re s\le2$ is $O(\exp(-c'\sqrt{|\Im s|}))$. Indeed, for $j\le c''\sqrt{|\Im s|}$ the uniform factor is at most $1/2$ because the integrated exponential has modulus at most $(1+\e^{2d})j^2/(d|\Im s|)$ uniformly on the strip. Choose $c''$ accordingly. The rest have product bounded by the exponential tilt from their total length. The atomic factors give $W_1$, the uniform factors give $W_2$, and their convolution gives $\nu$.
\end{proof}

\begin{locallemma}[Uniform bound after cancellation]
For some $c_1>0$, $\mathcal M(s)W(s)=O(\exp(-c_1\sqrt{|\Im s|}))$ uniformly at large height on $\sigma_1\le\Re s\le2$.
\end{locallemma}
\begin{proof}
The local reciprocal estimate below also follows from Titchmarsh's local expansion of $\log\zeta(s)$ and the unit-height zero count \cite[Thm.~9.6(B)]{titch}. For completeness we derive the bound used here. On compact positive strips $\zeta$ has polynomial growth at large height, by partial summation with $\lfloor x\rfloor=x+O(1)$, and $|\zeta(2+it)|\ge1/\zeta(2)$. In disks centered at $2+it$, take fixed nested radii less than $2$ reaching the required positive abscissae. Jensen's formula bounds the number of zeros in the intermediate disk by $O(\log(2+|t|))$. Divide by their disk Blaschke factors; choose the intermediate radius free of zeros, within fixed distinct inner and outer radii. The quotient is bounded by a polynomial from its boundary maximum, and its absolute value at the center is bounded below by $1/\zeta(2)$. Harnack's inequality applied to the logarithm of the ratio of the maximum to the absolute value bounds the reciprocal of the quotient by another polynomial on the inner disk. Each Blaschke factor there has absolute value at least a fixed multiple of the distance to its zero. Thus at distance at least $d_0\le1/2$ from the zeros,
\[
 \log^+|1/\zeta(s)|\ll \log(2+|t|)(1+|\log d_0|).
\]
Euler convergence treats the part to the right of $2$. The same argument, using a fixed number of overlapping disks if necessary, bounds the number of zeros in a unit-height interval in every fixed positive substrip by $O(\log(2+|t|))$.

For a high point in $\sigma_1\le\Re s\le2$, choose a circle around it of radius in $[r_0,2r_0]$ with $2r_0<\sigma_1-\sigma_0$. Excluding radial distances within a sufficiently small multiple of $1/\log(2+|t|)$ of each nearby zero still leaves such a radius. On this circle the reciprocal bound is $\exp(O(\log(2+|t|)\log\log(3+|t|)))$. The multiplier before the extra uniform smoothing is bounded on fixed strips. Pole cancellation and the maximum modulus principle carry the bound to the center. The decay of $W_2$ absorbs $\exp(O(\log |t|\log\log |t|))$, proving the stated bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{off}]
Put $K(t)=\int\e^{-\beta v}M(\e^{t+v})\,d\nu(v)$, using the zero extension. Its bilateral transform on $\Re s=2$ is $\mathcal M(s)W(s)$ by absolute convergence. The smoothing density makes $K$ continuous and the transform is integrable on that line, so Fourier inversion holds pointwise, including at integer jumps of $M$. Multiplying the inversion formula by $\e^{-\beta t}$ gives the probability average of $\e^{-\beta(t+v)}M(\e^{t+v})$. Move to $\Re s=\sigma_1$. The only residues are the surviving simple pair, giving a nonzero real sinusoid plus $O(\exp(-(\beta-\sigma_1)t))$. The residue is nonzero even for $m_*>1$ by the exact zero order $m_*-1$ of $W$ there. If $L$ is the support length of $\nu$, one period beginning at $\log Y$ gives a positive and a negative extremum. For sufficiently large $Y$ the error there is smaller than half the amplitude. Positivity of the probability measure supplies points of the asserted strict sizes, taking $c$ smaller than half the amplitude and $C_*=\exp(L+2\pi/\tau)$.
\end{proof}
In the case argument, failure of RH would give such a zero by the functional equation and conjugation. Since $\beta>1/2$, these excursions eventually exceed the two thresholds in Theorem~\ref{shorter}, and its window eventually contains $[Y,C_*Y]$.

%% file: assurance.tex
\section{Scope, further extensions, and assurance}
\para{Scope and further directions}
The exact onset in Theorem~\ref{explicit} is for the stated coefficient and window. The optimal coefficient and the shortest window at square-root amplitude remain open here. Theorem~\ref{shorter} gives no numerical onset.

\para{Research standard, status and verification}
Both theorems have candidate status under the written-proof route of the author's AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6, editorial edition 2 \cite{aimr}. Finite computations support Theorem~\ref{explicit}. Both AI reviewers checked the shorter-window argument against its stated inputs. The Bui--Florea--Heycock estimate remains an external dependency.

\para{AI assistance and actual human assessment}
Robert Barritz directed the study, Claude Fable suggested the original question, and Codex developed the proofs, code and manuscript. Claude Opus 5.5 reviewed the seven-page draft and GPT-6 Astra Pro reviewed its eight-page revision in separate conversations. No human mathematical examination is recorded.

\para{Tools and computational resources}
A local Windows workstation ran exact Python integer and rational arithmetic, Arb ball arithmetic through python-flint 0.9.0, and a segmented C\# sieve. All three integer methods agreed. Two interval checks certified the endpoint signs. These computations address the finite steps in Theorem~\ref{explicit}.

\para{Reproducibility and supporting material}
The article source, finite certificate and replay instructions accompany this paper in \texttt{signed-mertens-windows-v1-support.zip}. Start with \texttt{README.md}. The \emph{Verification and Reproducibility Report} at \texttt{verification/report.pdf} lists the separate dependencies of Theorem~\ref{shorter}.

\para{Reuse and declarations}
The author offers the original text, code and data under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}. Cited works and third-party software retain their applicable rights.

\para{Corrections}
Identify the version and the affected statement at \url{https://tally.so/r/XxVr7O}. Substantive corrections are linked to the affected edition under the author's protocol.